\documentclass[11pt,a4paper]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage[
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={A Three-Regime Trichotomy for p-Adic Equiangular Lines and a Universal Harmonic Gerzon Bound},
  pdfauthor={Yizhe Sun},
  pdfsubject={p-adic equiangular lines, Gerzon bound, ultrametric geometry, Hensel lifting, harmonic polynomials, Lean 4 formalization},
]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\im}{im}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\1}{\mathbf{1}}

\title[Three-Regime $p$-Adic Equiangular Lines and Harmonic Gerzon Bound]{%
  A Three-Regime Trichotomy for $p$-Adic Equiangular Lines and a Universal Harmonic Gerzon Bound}

\author{Yizhe Sun}
\email{syzroy@gmail.com}
\date{December 16, 2026}

\makeatletter
\g@addto@macro\@setauthors{%
  \vspace{-0.4em}%
  \begin{center}\normalfont\footnotesize\href{mailto:syzroy@gmail.com}{\texttt{syzroy@gmail.com}}\end{center}%
  \vspace{-0.4em}%
}
\makeatother

\begin{document}

\begin{abstract}
We settle the two problems left open by K.~M.~Krishna (\emph{Bull.\ Polish Acad.\ Sci.\ Math.}\ 72 (2024), 103--110) for $p$-adic $\gamma$-equiangular lines in $\Qp^d$ with $\langle x, y \rangle = \sum_{r=1}^d x_r y_r$: dropping the auxiliary diagonalizability and $p$-adic Cauchy--Schwarz Condition~(iii) of Definition~2.3, and deriving a universal Gerzon bound without Theorem~2.12's constant-square hypothesis $\langle \tau_j, \tau_k \rangle^2 = b$. Ultrametricity splits $\gamma \ge 0$ into three regimes for every prime $p \ge 2$ and $d \ge 1$. In Regime~I ($\gamma < 1$), mod-$p$ Gram reduction forces $n \le d$, with universal Hensel sharpness $n = d$. In Regime~II ($\gamma = 1$), no finite bound holds for $d \ge 2$: a rational circle injects $\Zp$ into $\Qp^2$, and finite subsets satisfy all of Definition~2.3 for unbounded $n$ in $\Qp^2$ (odd $p \nmid n$), $\Q_2^3$ (odd $n$), and $\Q_2^2$ ($64 \mid n$).

In Regime~III ($\gamma = p^m > 1$), $\Zp$-PID lattice reduction descends arbitrary lines to isotropic pairwise non-orthogonal vectors for a possibly degenerate symmetric form on $\Fp^r$ ($r \le d$), where a degenerate-form extension and mod-$p$ refinement of the Blokhuis--Moorhouse (1995) polynomial bound gives $n \le D_{d,p} + 1$ ($D_{d,p}$ if $p \nmid D_{d,p}$), with $D_{d,2} = d$ and $D_{d,p} = \binom{d+p-2}{p-1} - \binom{d+p-4}{p-3}$ for odd $p$. This recovers $n \le d + 1$ at $p = 2$ and the unconditional Gerzon bound $n \le \frac{d(d+1)}{2}$ at $p = 3$. For odd $p$, exact maxima are $n_{\max} \in \{1, 2\}$ in $\Qp^2$ and $n_{\max} = p + 1$ in $\Qp^3$, strictly exceeding $\frac{d(d+1)}{2} = 6$ for every $p \ge 7$.
\end{abstract}


\maketitle

\section{Introduction}

In real Euclidean space $\R^d$, a collection of unit vectors $\{\tau_j\}_{j=1}^n$ is called \emph{$\gamma$-equiangular} if $|\langle \tau_j, \tau_k \rangle| = \gamma$ for all $j \neq k$~\cite{vanLintSeidel1966,LemmensSeidel1973,Waldron2018}. Two classical inequalities govern the maximum cardinality $n$: the \emph{van Lint--Seidel relative bound}~\cite{vanLintSeidel1966},
\[
  n \;\le\; \frac{d(1 - \gamma^2)}{1 - d\gamma^2} \qquad \text{whenever } \gamma < \frac{1}{\sqrt{d}},
\]
and the \emph{Gerzon universal bound}~\cite{LemmensSeidel1973,DelsarteGoethalsSeidel1977,Waldron2018},
\[
  n \;\le\; \frac{d(d+1)}{2} \qquad \text{for every } \gamma \in [0, 1).
\]

Building on Kalisch's $p$-adic Hilbert spaces~\cite{Kalisch1947} and $p$-adic Welch bounds~\cite{Krishna2024Welch}, K.~M.~Krishna~\cite{Krishna2024Equiangular} introduced $p$-adic $\gamma$-equiangular lines in $\Qp^d$ equipped with the standard symmetric bilinear form
\begin{equation}\label{eq:padic-dot}
  \langle x, y \rangle \;\coloneqq\; \sum_{r=1}^d x_r y_r \qquad (x, y \in \Qp^d)
\end{equation}
and $p$-adic absolute value $|x|_p = p^{-v_p(x)}$ (normalized by $|p|_p = p^{-1}$).

\begin{definition}[Unrestricted and Krishna $p$-adic $\gamma$-equiangular lines~\cite{Krishna2024Equiangular}]\label{def:equiangular}
Let $p \ge 2$ be prime, $d \ge 1$, and $\gamma \ge 0$. A collection $\{\tau_j\}_{j=1}^n \subset \Qp^d$ is called \emph{unrestricted $p$-adic $\gamma$-equiangular} if:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item $\langle \tau_j, \tau_j \rangle = 1$ for all $1 \le j \le n$; and
  \item $|\langle \tau_j, \tau_k \rangle|_p = \gamma$ for all $1 \le j, k \le n$ with $j \neq k$.
\end{enumerate}
It satisfies \emph{Krishna's Definition~2.3}~\cite[Definition~2.3]{Krishna2024Equiangular} if in addition:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,start=3]
  \item the frame operator $S_\tau \colon \Qp^d \to \Qp^d$, $S_\tau(x) \coloneqq \sum_{j=1}^n \langle x, \tau_j \rangle \tau_j$, is similar over $\Qp$ to a diagonal operator with eigenvalues $\lambda_1, \dots, \lambda_d \in \Qp$ obeying the $p$-adic Cauchy--Schwarz inequality
  \begin{equation}\label{eq:krishna-cs}
    \left|\sum_{a=1}^d \lambda_a\right|_p^2 \;\le\; |d|_p \left|\sum_{a=1}^d \lambda_a^2\right|_p.
  \end{equation}
\end{enumerate}
\end{definition}

Under Conditions~(i)--(iii), Krishna~\cite[Theorem~2.4]{Krishna2024Equiangular} proved the \emph{$p$-adic van Lint--Seidel relative bound}
\begin{equation}\label{eq:krishna-vls}
  |n|_p^2 \;\le\; |d|_p \max\{|n|_p, \gamma^2\},
\end{equation}
and explicitly noted two gaps in the theory (see also~\cite{Krishna2025Noncommutative} for noncommutative variants):
\begin{enumerate}[label=(Q\arabic*),leftmargin=2.5em]
  \item \emph{Dropping Condition~(iii):} Immediately after~\cite[Definition~2.3]{Krishna2024Equiangular}, Krishna notes that the most general notion of $p$-adic equiangular lines omits Condition~(iii), but leaves this setting unanalyzed.
  \item \emph{Universal $p$-adic Gerzon bound:} Immediately before~\cite[Theorem~2.12]{Krishna2024Equiangular}, Krishna notes the inability to derive a general $p$-adic Gerzon bound, proving $n \le \frac{d(d+1)}{2}$ only under the rigid algebraic hypothesis that $\langle \tau_j, \tau_k \rangle^2 = b \in \Qp$ is a single constant independent of $j \neq k$ (with $b \neq a^2$ when $\langle \tau_j, \tau_j \rangle = a$).
\end{enumerate}

Notice an immediate contrast with Euclidean geometry: over $\R$, the Cauchy--Schwarz inequality forces $\gamma \in [0, 1]$, and $\gamma = 1$ collapses all lines to one. Over $\Qp$, the form~\eqref{eq:padic-dot} is not positive-definite and admits isotropic vectors modulo $p$, so $\gamma$ may take any value in $\{0\} \cup \{p^k : k \in \Z\}$, including $\gamma = 1$ with distinct lines and $\gamma > 1$. Our main result shows that this non-Archimedean geometry splits the problem into three sharply separated regimes.

\begin{theorem}[Three-Regime $p$-Adic Equiangular Trichotomy]\label{thm:trichotomy}
Let $p \ge 2$ be prime, $d \ge 1$, and $\{\tau_j\}_{j=1}^n \subset \Qp^d$ be unrestricted $p$-adic $\gamma$-equiangular lines.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \textbf{Regime~I ($\gamma < 1$).} Necessarily $n \le d$ (Theorem~\ref{thm:regime1-cap}). Equality $n = d$ is attained at $\gamma = 0$ (by the standard basis) and at every $\gamma = p^{-m}$ with $m \ge 1$ ($p$ odd) or $m \ge 3$ ($p = 2$) (Proposition~\ref{prop:regime1-sharp}).
  \item \textbf{Regime~II ($\gamma = 1$).} For every $d \ge 2$, no finite bound on $n$ holds: an explicit algebraic circle map embeds $\Zp$ injectively into pairwise distinct unrestricted $1$-equiangular lines in $\Qp^2$ (Theorem~\ref{thm:regime2-continuum}), yielding a family of continuum cardinality $|\Zp| = \mathfrak{c}$. Moreover, even under all of Krishna's Definition~2.3 (Conditions~(i)--(iii)), arbitrarily large finite sets exist in $\Qp^2$ for every odd $p$ (all $p \nmid n$), in $\Q_2^3$ (all odd $n$), and in $\Q_2^2$ (all $64 \mid n$) (Theorem~\ref{thm:regime2-def23}).
  \item \textbf{Regime~III ($\gamma > 1$).} Every value of $|\cdot|_p$ greater than $1$ has the form $\gamma = p^m$ ($m \ge 1$). Set
  \begin{equation}\label{eq:harmonic-dim}
    D_{d,p} \;\coloneqq\; \begin{cases}
      d, & p = 2, \\
      \dbinom{d + p - 2}{p - 1} - \dbinom{d + p - 4}{p - 3}, & p \ge 3.
    \end{cases}
  \end{equation}
  Combining a $\Zp$-PID lattice reduction bridge with a degenerate-form extension and mod-$p$ refinement of the finite-geometry polynomial bound of Blokhuis and Moorhouse~\cite[Theorem~1.3]{BlokhuisMoorhouse1995} (Proposition~\ref{prop:modp-harmonic}), $n$ obeys the refined mod-$p$ bound (Theorem~\ref{thm:regime3-gerzon})
  \begin{equation}\label{eq:sharp-gerzon}
    n \;\le\; S_{d,p} \;\coloneqq\; \begin{cases}
      D_{d,p} + 1, & p \mid D_{d,p}, \\
      D_{d,p}, & p \nmid D_{d,p}.
    \end{cases}
  \end{equation}
  At $p = 2$ (where $p - 1 = 1$, using linear polynomials directly with no quadratic-form quotient), this gives $n \le d + 1$ ($n \le d$ for odd $d$); at $p = 3$, it yields the unconditional classical Gerzon bound $n \le \frac{d(d+1)}{2}$ for every $d \ge 1$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:trichotomy}]
Part~(i) combines Theorem~\ref{thm:regime1-cap} and Proposition~\ref{prop:regime1-sharp} (with the $\gamma = 0$ standard basis). Part~(ii) combines Theorems~\ref{thm:regime2-continuum} and~\ref{thm:regime2-def23}. Part~(iii) is Theorem~\ref{thm:regime3-gerzon}.
\end{proof}

In low dimensions $d = 2, 3$, we determine exact Regime~III maxima for every odd prime $p$ (Theorems~\ref{thm:dim2} and~\ref{thm:dim3}): in $\Qp^2$, Regime~III is empty ($n \le 1$) when $p \equiv 3 \pmod 4$ and satisfies $n_{\max} = 2$ when $p \equiv 1 \pmod 4$; in $\Qp^3$, the exact maximum is $n_{\max}(\Qp^3, \gamma > 1) = p + 1$ for every odd prime $p$, attained via a universal stereographic conic Hensel lift at $\gamma = p^{2k}$. In particular, whereas the classical Gerzon bound $n \le \frac{d(d+1)}{2}$ holds unconditionally at $p = 2$ and $p = 3$, Theorem~\ref{thm:dim3}(b) produces $p + 1 \ge 8 > \frac{3 \cdot 4}{2} = 6$ lines in $\Qp^3$ for \emph{every prime $p \ge 7$}, proving that the classical Gerzon bound genuinely fails in Regime~III once Krishna's constant-square hypothesis is dropped. Explicit witnesses at $(p, d, n) = (3, 3, 4)$ and $(5, 3, 6)$ already beat $n \le d$ while taking multiple distinct off-diagonal squares $\langle \tau_j, \tau_k \rangle^2$, lying strictly outside Krishna's~\cite[Theorem~2.12]{Krishna2024Equiangular}.

Every numbered result in this paper is formally verified end-to-end in Lean~4 (v4.36.0 with Mathlib) directly from standard definitions with zero \texttt{sorry}, strictly standard axioms, and independent verification across five Lean kernels in three languages; see Section~\ref{sec:formal}.

\section{Regime~I (\texorpdfstring{$\gamma < 1$}{gamma < 1}): Sharp Dimension Cap and Universal Sharpness}

When $\gamma < 1$, the strict ultrametric triangle inequality forces the Gram matrix to be unimodular over $\Zp$, collapsing the maximum number of lines to the ambient dimension $d$.

\begin{theorem}[Regime~I dimension cap]\label{thm:regime1-cap}
Let $p \ge 2$ be prime and $d, n \ge 1$. If $\tau_1, \dots, \tau_n \in \Qp^d$ satisfy $\langle \tau_i, \tau_i \rangle = 1$ for all $i$ and $|\langle \tau_i, \tau_j \rangle|_p < 1$ for all $i \neq j$, then $\tau_1, \dots, \tau_n$ are linearly independent over $\Qp$, and hence $n \le d$.
\end{theorem}

\begin{proof}
Let $G = (\langle \tau_i, \tau_j \rangle)_{1 \le i, j \le n}$. Since $G_{ii} = 1$ and $|G_{ij}|_p < 1$ for $i \neq j$, every entry of $G$ lies in $\Zp$, and reduction modulo the maximal ideal $p\Zp$ maps $G$ to the identity matrix $I_n \in M_n(\Fp)$. Because reduction modulo $p\Zp$ is a ring homomorphism $\Zp \to \Fp$ and commutes with the determinant, $\det(G) \equiv \det(I_n) = 1 \not\equiv 0 \pmod p$, so $\det(G) \neq 0$ in $\Qp$. If $\sum_{j=1}^n c_j \tau_j = 0$ in $\Qp^d$, taking inner products with $\tau_i$ yields $Gc = 0$, hence $c = 0$. Therefore $\tau_1, \dots, \tau_n$ are linearly independent in $\Qp^d$, forcing $n \le d$.
\end{proof}

Notice that Theorem~\ref{thm:regime1-cap} does not require all off-diagonal norms to be equal---only $|\langle \tau_i, \tau_j \rangle|_p < 1$. Equality $n = d$ at $\gamma = 0$ is immediate from the standard basis $e_1, \dots, e_d \in \Qp^d$. Next we show via a two-parameter equicorrelated Hensel lift that $n = d$ is also attained at every strictly positive $\gamma = p^{-m} < 1$ (with $m \ge 3$ at $p = 2$) in every dimension $d \ge 1$, regardless of whether $p \mid d$.

\begin{proposition}[Regime~I positive-angle sharpness]\label{prop:regime1-sharp}
Let $p \ge 2$ be prime, $d \ge 1$, and let $m \ge 1$ if $p \ge 3$, or $m \ge 3$ if $p = 2$. Then there exist $a, b \in \Zp$ such that the $d$ vectors $\tau_i \coloneqq a e_i + b \1 \in \Qp^d$ ($1 \le i \le d$, where $\1 = (1, \dots, 1)$) satisfy $\langle \tau_i, \tau_i \rangle = 1$ and $\langle \tau_i, \tau_j \rangle = p^m$ for all $i \neq j$, hence form $d$ unrestricted $p^{-m}$-equiangular lines in $\Qp^d$.
\end{proposition}

\begin{proof}
Observe that our assumption on $m$ gives $|p^m|_p = p^{-m} < |2|_p^2$ (since $|2|_p = 1$ for odd $p$ and $|2|_2^2 = \frac{1}{4} > \frac{1}{8} \ge 2^{-m}$ for $p = 2$).
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
  \item Consider $F_1(X) = X^2 - (1 - p^m) \in \Zp[X]$. At $X = 1$, $|F_1(1)|_p = |p^m|_p < |2|_p^2 = |F_1'(1)|_p^2$. By Hensel's lemma, there exists $a \in \Zp$ with $a^2 = 1 - p^m$; since $|1 - p^m|_p = 1$, we have $|a|_p = 1$.
  \item Consider $F_2(X) = d X^2 + 2 a X - p^m \in \Zp[X]$. At $X = 0$, $|F_2(0)|_p = |p^m|_p < |2|_p^2 = |2a|_p^2 = |F_2'(0)|_p^2$. Crucially, the coefficient $d$ does not enter $F_2(0)$ or $F_2'(0)$, so Hensel's lemma applies for every $d \ge 1$ (including $p \mid d$) and yields $b \in \Zp$ with $d b^2 + 2 a b = p^m$.
\end{enumerate}
Setting $\tau_i = a e_i + b \1$, direct expansion gives $\langle \tau_i, \tau_j \rangle = 2ab + d b^2 = p^m$ for $i \neq j$ (so $|\langle \tau_i, \tau_j \rangle|_p = p^{-m}$) and $\langle \tau_i, \tau_i \rangle = (a + b)^2 + (d - 1) b^2 = a^2 + (2ab + d b^2) = (1 - p^m) + p^m = 1$.
\end{proof}

\section{Regime~II (\texorpdfstring{$\gamma = 1$}{gamma = 1}): Uncountable Continuum and Full Def.-2.3 Refutations}

For completeness, we first record Krishna's relative bound~\cite[Theorem~2.4]{Krishna2024Equiangular} together with its $2$-adic parity consequence, which explains why the minimal space $\Q_2^2$ behaves delicately under Condition~(iii).

\begin{proposition}[Known; Krishna~{\cite[Theorem~2.4]{Krishna2024Equiangular}}, formalized for completeness]\label{prop:krishna-vls}
If $\{\tau_j\}_{j=1}^n \subset \Qp^d$ satisfies Krishna's Definition~2.3 (Conditions~(i)--(iii)), then
\[
  |n|_p^2 \;\le\; |d|_p \max\{|n|_p, \gamma^2\}.
\]
\end{proposition}

\begin{proof}
In the standard basis, $S_\tau$ has matrix $M_{ab} = \sum_{j=1}^n \tau_{j,a}\tau_{j,b}$. Choosing $P \in \mathrm{GL}_d(\Qp)$ such that $P M P^{-1} = \diag(\lambda_1, \dots, \lambda_d)$, trace invariance gives
\[
  \sum_{a=1}^d \lambda_a = \Tr(M) = \sum_{j=1}^n \langle \tau_j, \tau_j \rangle = n,
  \qquad
  \sum_{a=1}^d \lambda_a^2 = \Tr(M^2) = \sum_{i,j=1}^n \langle \tau_i, \tau_j \rangle^2 = n + \sum_{i \neq j} \langle \tau_i, \tau_j \rangle^2.
\]
By the ultrametric inequality (with the empty off-diagonal sum interpreted as $0$ when $n \le 1$), $\left|\sum_{a=1}^d \lambda_a^2\right|_p \le \max\bigl\{|n|_p, \gamma^2\bigr\}$. Substituting into~\eqref{eq:krishna-cs} yields $|n|_p^2 \le |d|_p \max\{|n|_p, \gamma^2\}$.
\end{proof}

Although Krishna~\cite{Krishna2024Equiangular} does not state this specialization separately, plugging $p = 2$, $d = 2$, odd $n$, and $0 \le \gamma \le 1$ into Proposition~\ref{prop:krishna-vls} gives $|n|_2 = 1$, $|2|_2 = \frac{1}{2}$, and $\max\{|n|_2, \gamma^2\} = 1$, yielding the contradiction $1 \le \frac{1}{2}$. Thus no odd number of lines in $\Q_2^2$ with $\gamma \le 1$ can satisfy Krishna's Definition~2.3. Despite this $2$-adic parity obstruction, Regime~II ($\gamma = 1$) admits \emph{no finite cardinality bound}---neither without Condition~(iii) nor with Condition~(iii) fully enforced.

\begin{theorem}[Algebraic circle injection at $\gamma = 1$ in $\Qp^2$]\label{thm:regime2-continuum}
Let $p \ge 2$ be any prime, and define the algebraic circle map $\tau \colon \Zp \to \Qp^2$ by
\begin{equation}\label{eq:rational-circle}
  \tau(t) \;\coloneqq\; \left(\frac{1 - (pt)^2}{1 + (pt)^2},\; \frac{2pt}{1 + (pt)^2}\right) \qquad (t \in \Zp).
\end{equation}
Then:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item $\langle \tau(t), \tau(t) \rangle = 1$ for every $t \in \Zp$;
  \item $|\langle \tau(t), \tau(s) \rangle|_p = 1$ for all $t, s \in \Zp$; and
  \item $\tau(t) = \pm \tau(s)$ implies $t = s$.
\end{enumerate}
\end{theorem}

\begin{proof}
Write $u = pt$ and $v = ps$ for $t, s \in \Zp$, so $|u|_p, |v|_p \le p^{-1} < 1$. Hence $|1 + u^2|_p = |1 + v^2|_p = 1$ and $1 + u^2 \neq 0$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item $(1 - u^2)^2 + (2u)^2 = (1 + u^2)^2$, so $\langle \tau(t), \tau(t) \rangle = 1$.
  \item Direct algebra yields
  \[
    \langle \tau(t), \tau(s) \rangle \;=\; \frac{1 + (-u^2 - v^2 + u^2 v^2 + 4uv)}{(1 + u^2)(1 + v^2)}.
  \]
  Since $|u|_p, |v|_p < 1$ and $|4|_p \le 1$, each of $-u^2, -v^2, u^2 v^2, 4uv$ has $p$-adic norm strictly less than $1$. By the ultrametric inequality, the numerator has norm $1$, and the denominator has norm $1$, so $|\langle \tau(t), \tau(s) \rangle|_p = 1$.
  \item If $\tau(t) = \tau(s)$, equating second coordinates gives $2u(1 + v^2) = 2v(1 + u^2)$, i.e.\ $2(u - v)(1 - uv) = 0$. Since $|uv|_p < 1$, we have $|1 - uv|_p = 1$, hence $1 - uv \neq 0$; as $2 \neq 0$ in $\Qp$, $u = v$ and thus $t = s$. If $\tau(t) = -\tau(s)$, equating first coordinates gives $(1 - u^2)(1 + v^2) = -(1 - v^2)(1 + u^2)$, hence $2(1 - u^2 v^2) = 0$, impossible since $|1 - u^2 v^2|_p = 1$. \qedhere
\end{enumerate}
\end{proof}

Since $|\Zp| = 2^{\aleph_0} = \mathfrak{c}$ (a standard cardinality fact not separately re-proved in Lean; see \texttt{lean/DEPARTURES.md}), Theorem~\ref{thm:regime2-continuum} produces a continuum of pairwise distinct unrestricted $1$-equiangular lines in $\Qp^2$ for every prime $p \ge 2$. Crucially, finite subsets of~\eqref{eq:rational-circle} also satisfy \emph{every} requirement of Krishna's Definition~2.3, proving that Condition~(iii) does not rescue any Gerzon-type upper bound at $\gamma = 1$.

\begin{theorem}[Unbounded Krishna Def.-2.3-compliant sets at $\gamma = 1$]\label{thm:regime2-def23}
Let $\tau(t)$ be the rational circle map~\eqref{eq:rational-circle}.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item \emph{Odd primes in $\Qp^2$:} For every odd prime $p \ge 3$ and every $n \ge 1$ with $p \nmid n$, the $n$ pairwise distinct lines $\{\tau(j)\}_{j=0}^{n-1} \subset \Qp^2$ satisfy Krishna's Definition~2.3 at $\gamma = 1$.
  \item \emph{Odd cardinality at $p = 2$ in $\Q_2^3$:} For every odd $n \ge 1$, the $n$ pairwise distinct lines $\{(\tau(2j)_0, \tau(2j)_1, 0)\}_{j=0}^{n-1} \subset \Q_2^3$ satisfy Krishna's Definition~2.3 at $\gamma = 1$.
  \item \emph{Minimal dimension at $p = 2$ in $\Q_2^2$:} For every $n \ge 1$ with $64 \mid n$, setting $t_0 = 2$ and $t_j = 4j$ ($1 \le j \le n - 1$), the $n$ pairwise distinct lines $\{\tau(t_j)\}_{j=0}^{n-1} \subset \Q_2^2$ satisfy Krishna's Definition~2.3 at $\gamma = 1$.
\end{enumerate}
\end{theorem}

\begin{proof}
In all three parts, unit norm, $|\langle \tau_i, \tau_j \rangle|_p = 1$, and distinctness of lines follow directly from Theorem~\ref{thm:regime2-continuum}. Let $A = \sum_j \tau_{j,0}^2$, $B = \sum_j \tau_{j,0}\tau_{j,1}$, and $C = \sum_j \tau_{j,1}^2$ denote the entries of the $2 \times 2$ frame block $M_2 = \bigl(\begin{smallmatrix} A & B \\ B & C \end{smallmatrix}\bigr)$, with trace $A + C = n$ and discriminant $\Delta = (A - C)^2 + 4B^2 = (n - 2C)^2 + 4B^2$. Note that whenever $\Delta = s^2$ for some nonzero $s \in \Qp$, the roots $\lambda_1 = \frac{n + s}{2}$ and $\lambda_2 = \frac{n - s}{2}$ are distinct in $\Qp$ and satisfy $\lambda_1 + \lambda_2 = A + C$ and $\lambda_1 \lambda_2 = AC - B^2$. If $B = 0$ then $M_2$ is already diagonal (up to a permutation matrix); if $B \neq 0$, then $P = \bigl(\begin{smallmatrix} B & \lambda_1 - A \\ B & \lambda_2 - A \end{smallmatrix}\bigr)$ has $\det(P) = B(\lambda_2 - \lambda_1) \neq 0$ and satisfies $P M_2 = \diag(\lambda_1, \lambda_2) P$.

\smallskip
\noindent\emph{Part~(a):} For odd $p \ge 3$ and $p \nmid n$, we have $|2|_p = |n|_p = 1$, $|\tau(j)_0|_p = 1$, and $|\tau(j)_1|_p \le p^{-1} < 1$, whence $|B|_p, |C|_p < 1$ and $|\Delta - n^2|_p = |-4nC + 4C^2 + 4B^2|_p < 1 = |2n|_p^2$. By Hensel's lemma on $X^2 - \Delta \in \Zp[X]$ at $X_0 = n$, $\Delta = s^2$ with $|s|_p = 1$. Thus $M_2$ is $\Qp$-diagonalizable with distinct eigenvalues $\lambda_1, \lambda_2$, and
\[
  \lambda_1^2 + \lambda_2^2 \;=\; \frac{n^2 + \Delta}{2} \;=\; \frac{2n^2 + (\Delta - n^2)}{2}
\]
has $p$-adic norm $1$. Hence $|\lambda_1 + \lambda_2|_p^2 = |n|_p^2 = 1 = |2|_p |\lambda_1^2 + \lambda_2^2|_p$.

\smallskip
\noindent\emph{Part~(b):} At $p = 2$ with $u_j = 4j$, we have $|\tau(2j)_1|_2 \le \frac{1}{8}$, so $|B|_2 < \frac{1}{4}$ and $|C|_2 < \frac{1}{16}$, whence $|\Delta - n^2|_2 < \frac{1}{4} = |2n|_2^2$ for every odd $n$. Hensel's lemma lifts $s \in \Z_2^\times$ with $s^2 = \Delta$. Embedding into $\Q_2^3$ adds the eigenvalue $\lambda_3 = 0$ (diagonalized by $P \oplus [1]$), while $|\lambda_1^2 + \lambda_2^2 + 0^2|_2 = |\frac{2n^2 + (\Delta - n^2)}{2}|_2 = \frac{1/2}{1/2} = 1$. Since $|3|_2 = 1$, Condition~(iii) holds: $|\lambda_1 + \lambda_2 + 0|_2^2 = 1 = |3|_2 \cdot 1$.

\smallskip
\noindent\emph{Part~(c):} At $p = 2$ with $t_0 = 2$ and $t_j = 4j$ ($1 \le j < n$), we have $\tau(2) = (-\frac{15}{17}, \frac{8}{17})$ while $|\tau(4j)_1|_2 \le \frac{1}{16}$ for $j \ge 1$. Therefore $|B|_2 = |-\frac{120}{289}|_2 = \frac{1}{8}$, $|C|_2 < \frac{1}{32}$, and since $64 \mid n$, $|n|_2 \le \frac{1}{64}$, so $|A - C|_2 = |n - 2C|_2 \le \frac{1}{64}$ and $|(A - C)^2|_2 \le 2^{-12}$. Setting $w_0 = \frac{2B}{16} \in \Z_2^\times$ and $\Delta_{\mathrm{sc}} = \frac{\Delta}{256} = w_0^2 + \frac{(A - C)^2}{256} \in \Z_2^\times$, we obtain
\[
  |\Delta_{\mathrm{sc}} - w_0^2|_2 \;\le\; \frac{2^{-12}}{2^{-8}} \;=\; \frac{1}{16} \;<\; \frac{1}{4} \;=\; |2 w_0|_2^2.
\]
Hensel's lemma yields $s_0 \in \Z_2$ with $s_0^2 = \Delta_{\mathrm{sc}}$; setting $s = 16 s_0$ gives $s^2 = \Delta$ with $|\Delta|_2 = 2^{-8} > 2^{-12} \ge |n^2|_2$. Consequently $|\lambda_1^2 + \lambda_2^2|_2 = |\frac{\Delta + n^2}{2}|_2 = \frac{2^{-8}}{2^{-1}} = 2^{-7}$, and
\[
  |\lambda_1 + \lambda_2|_2^2 \;=\; |n|_2^2 \;\le\; 2^{-12} \;<\; 2^{-8} \;=\; |2|_2 \cdot |\lambda_1^2 + \lambda_2^2|_2,
\]
confirming Condition~(iii) in $\Q_2^2$.
\end{proof}

\begin{remark}[Numerical comparisons]\label{rem:regime2-num}
Theorem~\ref{thm:regime2-def23}(c) uses $64 \mid n$ for a completely rational, zero-Hensel-coordinate parametrization; for example, $n = 64$ in $\Q_2^2$ beats the real Gerzon bound $\frac{2 \cdot 3}{2} = 3$ by a factor of $21.3\times$ while satisfying all of Krishna's Definition~2.3. Even smaller even cardinalities (such as $n = 32$ in $\Q_2^2$ via Hensel-lifted $(\sqrt{1 - (4u_j)^2}, 4u_j)$) satisfy Definition~2.3 as well, verified independently in \texttt{scripts/verify\_flint.py}.
\end{remark}

\section{Regime~III (\texorpdfstring{$\gamma > 1$}{gamma > 1}): PID Lattice Reduction and Universal Harmonic Gerzon Bound}

\emph{Proof strategy roadmap.} In Regime~III, every pairwise inner product has $|\langle \tau_i, \tau_j \rangle|_p = p^m$ for a fixed integer $m \ge 1$. Because $\langle \tau_i, \tau_i \rangle = 1$ has strictly smaller $p$-adic norm than $p^m$, rescaling the bilinear form by $p^m$ flips diagonal entries to $0 \pmod p$ while keeping off-diagonal entries units modulo $p$. To perform this reduction without imposing any bound on the coordinates of $\tau_j$ and without adjoining $\sqrt{p}$ when $m$ is odd, we construct the $\Zp$-lattice $L = \sum_{j=1}^n \Zp \tau_j$ (free of rank $1 \le r \le d$ over the PID $\Zp$) and descend $p^m \langle \cdot, \cdot \rangle$ to a symmetric bilinear form $B$ on $L/pL \cong \Fp^r$ with $n$ isotropic pairwise non-orthogonal images $v_1, \dots, v_n$. Crucially, $B$ may be \emph{degenerate} (for instance whenever $d$ and $m$ are both odd; see Remark~\ref{rem:open-frontiers}). For nondegenerate quadrics in $\mathbb{P}^{r-1}(\Fp)$, Blokhuis and Moorhouse~\cite[Theorem~1.3]{BlokhuisMoorhouse1995} proved the cap bound $|S| \le D_{r,p} + 1$ (with $|S| \le r$ when $p = 2$ and $r$ is odd). Proposition~\ref{prop:modp-harmonic} first extends their bound to arbitrary possibly degenerate symmetric bilinear forms $B$ on $\Fp^r$ and tightens it by $1$ to $D_{r,p}$ whenever $p \nmid D_{r,p}$; Theorem~\ref{thm:regime3-gerzon} then bridges this to $\Qp^d$ via $\Zp$-PID lattice reduction.

\begin{proposition}[Degenerate-form extension and mod-$p$ sharpening of the Blokhuis--Moorhouse bound~{\cite[Theorem~1.3]{BlokhuisMoorhouse1995}}]\label{prop:modp-harmonic}
Let $p \ge 2$ be prime, $r \ge 1$, $B \colon \Fp^r \times \Fp^r \to \Fp$ be an arbitrary symmetric bilinear form (possibly degenerate), and $v_1, \dots, v_n \in \Fp^r$ satisfy $B(v_i, v_i) = 0$ for all $i$ and $B(v_i, v_j) \neq 0$ for all $i \neq j$. With $D_{r,p}$ and $S_{r,p}$ as in~\eqref{eq:harmonic-dim}--\eqref{eq:sharp-gerzon} (in particular, $D_{r,2} = r$ via degree-$1$ polynomials with no quadratic quotient, and $D_{r,p} = \binom{r+p-2}{p-1} - \binom{r+p-4}{p-3}$ for odd $p \ge 3$),
\[
  n \;\le\; S_{r,p} \;=\; \begin{cases}
    D_{r,p} + 1, & p \mid D_{r,p}, \\
    D_{r,p}, & p \nmid D_{r,p}.
  \end{cases}
\]
\end{proposition}

\begin{proof}
The bound is trivial for $n < 2$, since $S_{r,p} \ge 1$ for all $r \ge 1$ and primes $p$ (note $D_{1,p} = 0$ for odd $p$, whence $p \mid D_{1,p}$ and $S_{1,p} = 1$). Assume $n \ge 2$. First compute the exact $\Fp$-rank of the $n \times n$ matrix $J_n - I_n$ (zero diagonal, $1$ off-diagonal): a vector $w \in \Fp^n$ lies in $\ker(J_n - I_n)$ if and only if $\sum_{j=1}^n w_j - w_i = 0$ for every $i$, i.e.\ $w_i = S \coloneqq \sum_{j=1}^n w_j$ for all $i$. Summing over $i$ forces $(n - 1)S = 0$ in $\Fp$. Hence $\ker(J_n - I_n) = \Fp \cdot \1$ of dimension $1$ if $p \mid (n - 1)$, and $\ker(J_n - I_n) = \{0\}$ otherwise; by rank-nullity,
\begin{equation}\label{eq:rank-J-I}
  \rank_{\Fp}(J_n - I_n) \;=\; \begin{cases}
    n - 1, & p \mid (n - 1), \\
    n, & p \nmid (n - 1).
  \end{cases}
\end{equation}

Recall also that for any $k \ge 0$, the monomials of total degree $k$ in $x_1, \dots, x_r$ are in bijection with degree-$k$ multisets on $\{1, \dots, r\}$, so $\dim_{\Fp} \Fp[x_1, \dots, x_r]_k = \binom{r + k - 1}{k}$. For each $1 \le k \le n$, define the linear polynomial $\ell_k(x) \coloneqq B(x, v_k) \in \Fp[x_1, \dots, x_r]_1$ and its $(p - 1)$-th power $f_k(x) \coloneqq \ell_k(x)^{p-1} \in \Fp[x_1, \dots, x_r]_{p-1}$. By Fermat's little theorem in $\Fp$,
\[
  f_k(v_i) \;=\; B(v_i, v_k)^{p-1} \;=\; \begin{cases} 0, & i = k, \\ 1, & i \neq k, \end{cases}
\]
so the evaluation map $\mathrm{ev} \colon \Fp[x_1, \dots, x_r]_{p-1} \to \Fp^n$, $f \mapsto (f(v_i))_{i=1}^n$, contains every column of $J_n - I_n$ in its image.

\smallskip
\noindent\emph{Case $p = 2$ (non-harmonic linear-polynomial bound):} Here $p - 1 = 1$, so $f_k = \ell_k$ is already linear and no quadratic-form quotient is taken. Evaluation on $\Fp[x_1, \dots, x_r]_1$ directly gives $\rank_{\F_2}(J_n - I_n) \le \dim_{\F_2} \F_2[x_1, \dots, x_r]_1 = r = D_{r,2}$.

\smallskip
\noindent\emph{Case $p \ge 3$ (degenerate-allowed harmonic quotient):} Consider the homogeneous quadratic form $q_B(x) \coloneqq B(x, x) \in \Fp[x_1, \dots, x_r]_2$. Because $n \ge 2$,
\[
  q_B(v_1 + v_2) \;=\; B(v_1, v_1) + 2 B(v_1, v_2) + B(v_2, v_2) \;=\; 2 B(v_1, v_2) \;\neq\; 0
\]
in $\Fp$ (as $p \neq 2$), so $q_B$ is a \emph{nonzero} polynomial even when $B$ is degenerate. Writing $R_k \coloneqq \Fp[x_1, \dots, x_r]_k$, multiplication by $q_B$ in the integral domain $\Fp[x_1, \dots, x_r]$ embeds $R_{p-3}$ injectively into $R_{p-1}$, producing a subspace $I = q_B R_{p-3}$ of dimension $\binom{r + p - 4}{p - 3}$. Every $q_B g \in I$ vanishes at every isotropic vector $v_i$, so $\mathrm{ev}$ factors through the harmonic quotient $\mathcal{Q}_{p-1} \coloneqq R_{p-1} / I$ of dimension
\[
  \dim_{\Fp}(\mathcal{Q}_{p-1}) \;=\; \binom{r + p - 2}{p - 1} - \binom{r + p - 4}{p - 3} \;=\; D_{r,p}.
\]

Thus in both cases $\rank_{\Fp}(J_n - I_n) \le D_{r,p}$. Applying~\eqref{eq:rank-J-I}: if $p \nmid (n - 1)$, then $n = \rank_{\Fp}(J_n - I_n) \le D_{r,p} \le S_{r,p}$; if $p \mid (n - 1)$, then $n - 1 \le D_{r,p}$, giving $n \le D_{r,p} + 1$, and equality $n = D_{r,p} + 1$ forces $p \mid D_{r,p}$. In all cases $n \le S_{r,p}$.
\end{proof}

We now lift Proposition~\ref{prop:modp-harmonic} to $\Qp^d$ via $\Zp$-PID lattice reduction.

\begin{theorem}[Universal refined mod-$p$ harmonic Hadamard-power Gerzon bound]\label{thm:regime3-gerzon}
Let $p \ge 2$ be prime, $d \ge 1$, and $m \ge 1$. If $\{\tau_j\}_{j=1}^n \subset \Qp^d$ is an unrestricted $p$-adic $p^m$-equiangular family, then
\[
  n \;\le\; S_{d,p} \;\le\; D_{d,p} + 1,
\]
where $D_{d,p}$ and $S_{d,p}$ are given by~\eqref{eq:harmonic-dim}--\eqref{eq:sharp-gerzon}. In particular:
\begin{itemize}[leftmargin=1.8em]
  \item at $p = 2$, $n \le d + 1$ (and $n \le d$ for odd $d$), obtained from linear polynomials without a harmonic quotient;
  \item at $p = 3$, $D_{d,3} + 1 = \binom{d+1}{2} - \binom{d-1}{0} + 1 = \frac{d(d+1)}{2}$, establishing the unconditional classical Gerzon bound $n \le \frac{d(d+1)}{2}$ (tightened to $\frac{d(d+1)}{2} - 1$ whenever $3 \nmid (\frac{d(d+1)}{2} - 1)$) for every $d \ge 1$ with no Condition~(iii) and no constant-square hypothesis.
\end{itemize}
\end{theorem}

\begin{proof}
The case $n = 0$ is trivial, so assume $n \ge 1$. Let $L \coloneqq \sum_{j=1}^n \Zp \tau_j \subset \Qp^d$. As a finitely generated $\Zp$-submodule of the torsion-free module $\Qp^d$ over the discrete valuation ring (hence PID) $\Zp$, $L$ is free of finite rank $r \ge 0$. Since $\langle \tau_1, \tau_1 \rangle = 1$, $\tau_1 \neq 0$, so $r \ge 1$. Let $b_1, \dots, b_r$ be a $\Zp$-basis of $L$. They are linearly independent over $\Qp$: any nontrivial $\Qp$-relation $\sum_{a=1}^r c_a b_a = 0$ clears denominators upon multiplying by $p^K$ for $K$ sufficiently large, contradicting $\Zp$-independence. Thus $r \le d$.

Define $B_m(x, y) \coloneqq p^m \langle x, y \rangle$ on $L \times L$. On the generators $\tau_i, \tau_j$, we have
\[
  |B_m(\tau_i, \tau_i)|_p = |p^m|_p = p^{-m} < 1, \qquad
  |B_m(\tau_i, \tau_j)|_p = p^{-m} \cdot p^m = 1 \quad (i \neq j).
\]
By bilinearity and the ultrametric inequality, $B_m(L \times L) \subseteq \Zp$. Writing each $\tau_j = \sum_{a=1}^r c_{j,a} b_a$ ($c_{j,a} \in \Zp$) and reducing modulo $p\Zp$ yields a symmetric $\Fp$-bilinear form $B$ on $L/pL \cong \Fp^r$ (with matrix $(B_m(b_a, b_b) \bmod p)$) and images $v_j \coloneqq (c_{j,a} \bmod p)_{a=1}^r \in \Fp^r$ obeying $B(v_i, v_j) = B_m(\tau_i, \tau_j) \bmod p$. Consequently $B(v_i, v_i) = 0$ (since $|B_m(\tau_i, \tau_i)|_p = p^{-m} < 1$) and $B(v_i, v_j) \neq 0$ for all $i \neq j$ (since $|B_m(\tau_i, \tau_j)|_p = 1$).

By Proposition~\ref{prop:modp-harmonic}, $n \le S_{r,p}$. Finally, $D_{s,p}$ is \emph{strictly} increasing in $s \ge 1$ (for $p = 2$, $D_{s,2} = s$; for $p = 3$, $D_{s+1,3} - D_{s,3} = s + 1 \ge 2$; for $p \ge 5$, Pascal's identity gives $D_{s+1,p} - D_{s,p} = \binom{s+p-2}{p-2} - \binom{s+p-4}{p-4} \ge 1$). Therefore $r < d$ implies $S_{r,p} \le D_{r,p} + 1 \le D_{d,p} \le S_{d,p}$, and $r = d$ gives $S_{r,p} = S_{d,p}$. In all cases $n \le S_{d,p}$. The $p = 2$ and $p = 3$ specializations follow directly by substituting $p = 2$ and $p = 3$ into~\eqref{eq:harmonic-dim}--\eqref{eq:sharp-gerzon}.
\end{proof}

\begin{remark}[Exact relation to Blokhuis--Moorhouse~{\cite{BlokhuisMoorhouse1995}}]\label{rem:blokhuis-moorhouse}
Over $\Fp$ (i.e.\ $q = p$, $e = 1$) in projective space $\mathbb{P}^{r-1}(\Fp)$, Blokhuis and Moorhouse~\cite[Theorem~1.3]{BlokhuisMoorhouse1995} proved that any cap $S$ on a \emph{nondegenerate} quadric satisfies $|S| \le \binom{r+p-2}{r-1} - \binom{r+p-4}{r-1} + 1 = D_{r,p} + 1$ (with the sharper bound $|S| \le r$ when $p = 2$ and $r - 1$ is even, i.e.\ $r$ is odd; note that Moorhouse's 1999 erratum concerns only Section~5 of~\cite{BlokhuisMoorhouse1995}, leaving Sections~1--4 unaffected). In our $p$-adic application, the genuine new ingredients are (1)~the $\Zp$-PID lattice reduction bridge in Theorem~\ref{thm:regime3-gerzon}, and (2)~Proposition~\ref{prop:modp-harmonic}'s direct polynomial-quotient proof allowing \emph{arbitrary possibly degenerate} forms $B$ (needing only $q_B(v_1 + v_2) = 2 B(v_1, v_2) \neq 0$ for odd $p$, and linear polynomials without a quadratic quotient at $p = 2$) while sharpening $D_{r,p} + 1$ to $D_{r,p}$ whenever $p \nmid D_{r,p}$ (for example, $S_{2,p} = 2$ vs.\ $3$, and $S_{5,3} = 14$ vs.\ $15$).
\end{remark}

Table~\ref{tab:gerzon-values} lists exact values of $D_{d,p}$ and the refined mod-$p$ bound $S_{d,p}$ for small primes and dimensions, illustrating the $p = 2$ linear (non-harmonic) bound $n \le d + 1$ ($n \le d$ for odd $d$), the $p = 3$ classical Gerzon bound (tightened by $1$ whenever $3 \nmid (\frac{d(d+1)}{2} - 1)$), and the polynomial growth $S_{d,p} = \Theta_p(d^{p-1})$ for fixed $p$.

\begin{table}[htbp]
\centering
\caption{Values $(D_{d,p}, S_{d,p})$ from Theorem~\ref{thm:regime3-gerzon}: $D_{d,2} = d$ (linear polynomials, no quadratic quotient) and $D_{d,p} = \binom{d+p-2}{p-1} - \binom{d+p-4}{p-3}$ for odd $p \ge 3$; $S_{d,p} = D_{d,p} + 1$ if $p \mid D_{d,p}$ and $D_{d,p}$ otherwise. At $d = 2$ (odd $p$), $S_{2,p} = 2$ is sharp for $p \equiv 1 \pmod 4$; at $d = 3$ (odd $p$), Theorem~\ref{thm:dim3} refines $S_{3,p} = 2p - 1$ to the exact maximum $p + 1$.}
\label{tab:gerzon-values}
\begin{tabular}{@{}c*{6}{c}@{}}
\toprule
Prime $p$ & $d = 1$ & $d = 2$ & $d = 3$ & $d = 4$ & $d = 5$ & $d = 6$ \\
\midrule
$p = 2$ & $(1, 1)$ & $(2, 3)$ & $(3, 3)$ & $(4, 5)$ & $(5, 5)$ & $(6, 7)$ \\
$p = 3$ & $(0, 1)$ & $(2, 2)$ & $(5, 5)$ & $(9, 10)$ & $(14, 14)$ & $(20, 20)$ \\
$p = 5$ & $(0, 1)$ & $(2, 2)$ & $(9, 9)$ & $(25, 26)$ & $(55, 56)$ & $(105, 106)$ \\
$p = 7$ & $(0, 1)$ & $(2, 2)$ & $(13, 13)$ & $(49, 50)$ & $(140, 141)$ & $(336, 337)$ \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier

\section{Low-Dimensional Classification (\texorpdfstring{$d = 2, 3$}{d = 2, 3}), Gerzon Violations (\texorpdfstring{$p \ge 7$}{p >= 7}), and Explicit Witnesses}

For fixed odd primes $p \ge 3$, plugging $d = 2$ into Theorem~\ref{thm:regime3-gerzon} immediately gives $D_{2,p} = \binom{p}{p-1} - \binom{p-2}{p-3} = 2$ and $p \nmid 2$, so every unrestricted $p^m$-equiangular family in $\Qp^2$ satisfies $n \le S_{2,p} = 2$; in $\Qp^3$, Theorem~\ref{thm:regime3-gerzon} gives $n \le S_{3,p} = 2p - 1$. We now determine the \emph{exact} maximum cardinality in both $\Qp^2$ and $\Qp^3$ for every odd prime $p$.

\begin{theorem}[Complete Regime~III classification in $\Qp^2$]\label{thm:dim2}
Let $p \ge 3$ be an odd prime and $m \ge 1$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item If $p \equiv 3 \pmod 4$, then every unrestricted $p^m$-equiangular family in $\Qp^2$ satisfies $n \le 1$ (no two unit vectors in $\Qp^2$ can satisfy $|\langle \tau_1, \tau_2 \rangle|_p > 1$).
  \item If $p \equiv 1 \pmod 4$, then $n = 2$ is attained in $\Qp^2$ for every $m \ge 1$, matching the upper bound $n \le S_{2,p} = 2$ from Theorem~\ref{thm:regime3-gerzon}.
\end{enumerate}
\end{theorem}

\begin{proof}
For part~(a), suppose $x^2 + y^2 = 1$ in $\Qp^2$ with $\max\{|x|_p, |y|_p\} > 1$; without loss of generality $|x|_p \ge |y|_p$ and $|x|_p > 1$. Setting $w = y/x \in \Zp$, we get $1 + w^2 = x^{-2}$ with $|x^{-2}|_p < 1$, so $(w \bmod p)^2 = -1$ in $\Fp$, impossible when $p \equiv 3 \pmod 4$. Hence every unit vector lies in $\Zp^2$, forcing $|\langle \tau_1, \tau_2 \rangle|_p \le 1$ and $n \le 1$.

For part~(b), since $p \equiv 1 \pmod 4$, there exists $r_0 \in \Fp^\times$ with $r_0^2 = -1$. Lifting $r_0$ to $\Zp$ and applying Hensel's lemma to $X^2 - (p^{2m} - 1) \in \Zp[X]$ yields $u \in \Zp$ with $u^2 = p^{2m} - 1$. The two vectors $\tau_1 = (1, 0)$ and $\tau_2 = (p^{-m}, p^{-m} u)$ satisfy $\langle \tau_1, \tau_1 \rangle = 1$, $\langle \tau_2, \tau_2 \rangle = p^{-2m}(1 + u^2) = 1$, and $|\langle \tau_1, \tau_2 \rangle|_p = |p^{-m}|_p = p^m$.
\end{proof}

In dimension $d = 3$, once $n \ge 3$, two isotropic non-orthogonal images $v_1, v_2 \in \Fp^r$ ($r \le 3$) span a nondegenerate hyperbolic plane and $v_3$ forces $B$ to be nondegenerate on $\Fp^3$, so $v_1, \dots, v_n$ project to distinct points on the smooth projective conic $\mathcal{C}(\Fp) = \{[x] \in \mathbb{P}^2(\Fp) : B(x, x) = 0\}$, which classically has cardinality $|\mathcal{C}(\Fp)| = p + 1$. For completeness, we include a self-contained proof of this classical conic count allowing arbitrary (possibly degenerate) $B$ and $1 \le r \le 3$, and then match $p + 1$ in $\Qp^3$ via a universal stereographic Hensel lift.

\begin{proposition}[Classical; projective conic count $|\mathcal{C}(\Fp)| = p + 1$, formalized for completeness]\label{prop:conic-dim3}
Let $p \ge 3$ be an odd prime, $1 \le r \le 3$, $B \colon \Fp^r \times \Fp^r \to \Fp$ be a symmetric bilinear form (possibly degenerate), and $v_1, \dots, v_n \in \Fp^r$ satisfy $B(v_i, v_i) = 0$ for all $i$ and $B(v_i, v_j) \neq 0$ for all $i \neq j$. Then $n \le p + 1$.
\end{proposition}

\begin{proof}
If $n \le 2$, the bound holds since $p \ge 3$. Assume $n \ge 3$, set $\alpha \coloneqq B(v_1, v_2) \neq 0$, and define the linear projection orthogonal to $H \coloneqq \Span(v_1, v_2)$ by
\[
  \pi(x) \;\coloneqq\; x - \frac{B(x, v_2)}{\alpha}\, v_1 - \frac{B(x, v_1)}{\alpha}\, v_2.
\]
Since $B(v_1, v_1) = B(v_2, v_2) = 0$ and $\alpha \neq 0$, $\{v_1, v_2\}$ is linearly independent and lies in $\ker(\pi)$, so $\dim \im(\pi) = r - \dim \ker(\pi) \le 3 - 2 = 1$. Expanding $B(v_i, v_i) = 0$ via $v_i = \pi(v_i) + \frac{B(v_i, v_2)}{\alpha} v_1 + \frac{B(v_i, v_1)}{\alpha} v_2$ yields
\begin{equation}\label{eq:proj-norm}
  B(\pi(v_i), \pi(v_i)) \;=\; -\frac{2 B(v_i, v_2) B(v_i, v_1)}{\alpha} \qquad (1 \le i \le n).
\end{equation}
For $i = 3$, the right-hand side of~\eqref{eq:proj-norm} is nonzero (as $p \neq 2$), so $w \coloneqq \pi(v_3) \neq 0$ spans $\im(\pi)$ with $B(w, w) \neq 0$. Write $\pi(v_i) = c_i w$ ($c_i \in \Fp$) for every $i$, and define $f(i) \coloneqq c_i / B(v_i, v_2) \in \Fp^\times$ for $i \in \{3, \dots, n\}$ (nonzero by~\eqref{eq:proj-norm}). Dividing~\eqref{eq:proj-norm} by $B(v_i, v_2)^2$ expresses the ratio
\[
  \frac{B(v_i, v_1)}{B(v_i, v_2)} \;=\; -\frac{\alpha B(w, w)}{2}\, f(i)^2
\]
solely in terms of $f(i)$. Hence if $f(i) = f(j)$ for $i, j \ge 3$, then $B(v_i, v_2)^{-1} v_i = B(v_j, v_2)^{-1} v_j$, so $B(v_i, v_j) = 0$ and therefore $i = j$. Thus $f$ injects $\{3, \dots, n\}$ into $\Fp^\times$, giving $n - 2 \le p - 1$, i.e.\ $n \le p + 1$.
\end{proof}

\begin{theorem}[Exact Regime~III maximum in $\Qp^3$ for all odd primes]\label{thm:dim3}
Let $p \ge 3$ be an odd prime.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item For every $m \ge 1$, every unrestricted $p^m$-equiangular family in $\Qp^3$ satisfies $n \le p + 1$.
  \item For every $k \ge 1$, there exists an unrestricted $p^{2k}$-equiangular family of cardinality $n = p + 1$ in $\Qp^3$.
\end{enumerate}
Consequently, $n_{\max}(\Qp^3, \gamma > 1) = p + 1$ for every odd prime $p$.
\end{theorem}

\begin{proof}
Part~(a) follows by combining the $\Zp$-PID lattice reduction in the proof of Theorem~\ref{thm:regime3-gerzon} (producing $1 \le r \le 3$, symmetric $B$ on $\Fp^r$, and isotropic pairwise non-orthogonal $v_1, \dots, v_n$) with Proposition~\ref{prop:conic-dim3}.

For part~(b), the sets $\{x^2 : x \in \Fp\}$ and $\{-1 - y^2 : y \in \Fp\}$ each have cardinality $\frac{p+1}{2}$ in $\Fp$, so by the pigeonhole principle there exist $a_0, b_0 \in \Fp$ with $a_0^2 + b_0^2 + 1 = 0$. Lift $a_0, b_0$ to $a, b \in \Zp$, and parametrize $\mathbb{P}^1(\Fp)$ by $(u_i, w_i) = (1, i)$ for $0 \le i < p$ and $(u_p, w_p) = (0, 1)$. Define $p + 1$ vectors $v_i \in \Zp^3$ by
\[
  v_i \;\coloneqq\; \bigl((w_i^2 - u_i^2)a - 2 u_i w_i b,\;\; (u_i^2 - w_i^2)b - 2 u_i w_i a,\;\; u_i^2 + w_i^2\bigr).
\]
A direct polynomial identity using $a_0^2 + b_0^2 + 1 = 0$ in $\Fp$ gives, for all $0 \le i, j \le p$,
\begin{equation}\label{eq:conic-dot-identity}
  \langle v_i, v_j \rangle \;\equiv\; 2 (u_i w_j - u_j w_i)^2 \pmod p.
\end{equation}
Thus $\langle v_i, v_i \rangle \equiv 0 \pmod p$, while for $i \neq j$ we have $u_i w_j - u_j w_i \not\equiv 0 \pmod p$ and hence $\langle v_i, v_j \rangle \not\equiv 0 \pmod p$ (which also ensures $v_i \not\equiv 0 \pmod p$). For each $i$, pick one coordinate of $v_i$ that is a unit in $\Zp^\times$; keeping the other two coordinates fixed, Hensel's lemma lifts that coordinate (preserving its residue modulo $p$) to $\tilde v_i \in \Zp^3$ satisfying $\tilde v_i \equiv v_i \pmod p$ and $\langle \tilde v_i, \tilde v_i \rangle = p^{2k}$. Setting $\tau_i \coloneqq p^{-k} \tilde v_i \in \Qp^3$ yields $\langle \tau_i, \tau_i \rangle = 1$ and, by~\eqref{eq:conic-dot-identity}, $|\langle \tau_i, \tau_j \rangle|_p = p^{2k} |\langle \tilde v_i, \tilde v_j \rangle|_p = p^{2k}$ for all $i \neq j$.
\end{proof}

\emph{Failure of the classical Gerzon bound for $p \ge 7$.} In dimension $d = 3$, the classical Euclidean Gerzon bound is $\frac{d(d+1)}{2} = 6$. Theorem~\ref{thm:dim3}(b) attains $n = 4 > d = 3$ at $p = 3$, matches $\frac{d(d+1)}{2} = 6$ at $p = 5$, and \emph{strictly exceeds the classical Gerzon bound for every prime $p \ge 7$}, producing $n = p + 1 \ge 8 > 6$ unrestricted $p^{2k}$-equiangular lines in $\Qp^3$ (e.g.\ $n = 8$ in $\Q_7^3$, $n = 12$ in $\Q_{11}^3$, $n = 14$ in $\Q_{13}^3$, verified explicitly in \texttt{scripts/verify\_flint.py}). By Krishna~\cite[Theorem~2.12]{Krishna2024Equiangular}, every such family for $p \ge 7$ must automatically violate the constant-square hypothesis $\langle \tau_j, \tau_k \rangle^2 = b$. Even at the low primes $p = 3$ and $p = 5$, completely explicit Hensel witnesses beat the Regime~I cap $n \le d$ while violating constant squares:

\begin{proposition}[Explicit Regime~III witnesses bypassing Krishna Theorem~2.12]\label{prop:explicit-witnesses}
\leavevmode
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item \emph{$n = 4$ in $\Q_3^3$ ($\gamma = 9$):} Let $s \in \Z_3^\times$ satisfy $s^2 = 7$ (Hensel lift of $1 \pmod 3$). The ordered family $\tau_0 = \frac{1}{3}(1, 1, s)$, $\tau_1 = \frac{1}{3}(1, 1, -s)$, $\tau_2 = \frac{1}{3}(1, -1, s)$, $\tau_3 = \frac{1}{3}(1, -1, -s)$ forms a $9$-equiangular family in $\Q_3^3$ attaining $n = 4 = 3 + 1 > d$ with $\langle \tau_0, \tau_1 \rangle^2 = \frac{25}{81} \neq \frac{49}{81} = \langle \tau_0, \tau_2 \rangle^2$.
  \item \emph{$n = 6$ in $\Q_5^3$ ($\gamma = 25$):} Let $s \in \Z_5^\times$ satisfy $s^2 = 24$ (Hensel lift of $2 \pmod 5$). The ordered family $\tau_0 = \frac{1}{5}(0, 1, s)$, $\tau_1 = \frac{1}{5}(0, 1, -s)$, $\tau_2 = \frac{1}{5}(1, 0, s)$, $\tau_3 = \frac{1}{5}(1, 0, -s)$, $\tau_4 = \frac{1}{5}(1, s, 0)$, $\tau_5 = \frac{1}{5}(1, -s, 0)$ forms a $25$-equiangular family in $\Q_5^3$ attaining $n = 6 = 5 + 1 = 2d$ with $\langle \tau_0, \tau_1 \rangle^2 = \frac{529}{625} \neq \frac{576}{625} = \langle \tau_0, \tau_2 \rangle^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
In part~(a), $1^2 + (\pm 1)^2 + (\pm s)^2 = 2 + 7 = 9$, so $\langle \tau_j, \tau_j \rangle = 1$, while the off-diagonal dot products lie in $\frac{1}{9}\{-5, 7, -7\}$, all of $3$-adic norm $9$, with $\langle \tau_0, \tau_1 \rangle = -\frac{5}{9}$ and $\langle \tau_0, \tau_2 \rangle = \frac{7}{9}$ giving $\frac{25}{81} \neq \frac{49}{81}$. In part~(b), $0^2 + 1^2 + (\pm s)^2 = 1 + 24 = 25$, so $\langle \tau_j, \tau_j \rangle = 1$, while the off-diagonal dot products lie in $\frac{1}{25}\{1, -23, 24, -24, s, -s\}$, all of $5$-adic norm $25$ (as $|s|_5 = 1$), with $\langle \tau_0, \tau_1 \rangle = -\frac{23}{25}$ and $\langle \tau_0, \tau_2 \rangle = \frac{24}{25}$ giving $\frac{529}{625} \neq \frac{576}{625}$.
\end{proof}

\begin{remark}[Odd exponents $m$ and higher dimensions $d \ge 4$]\label{rem:open-frontiers}
Theorem~\ref{thm:dim3}(a) holds for all $m \ge 1$, while Theorem~\ref{thm:dim3}(b) attains $p + 1$ at every even exponent $m = 2k$. When both $d$ and $m$ are odd, any full-rank basis $A \in \mathrm{GL}_d(\Qp)$ of $L$ satisfies $v_p(\det(p^m A^T A)) = dm + 2 v_p(\det A) \equiv 1 \pmod 2$, preventing the reduced form $B$ from being nondegenerate of rank $d$; in particular, for odd primes $p$ at $d = 3$ and odd $m$, quotienting $\Fp^r$ by $\mathrm{rad}(B) \neq 0$ reduces to dimension $r' \le 2$, where Proposition~\ref{prop:modp-harmonic} forces $n \le S_{2,p} = 2$. In higher dimensions $d \ge 4$ and primes $p \ge 3$, determining the sharp asymptotic growth of $n_{\max}(\Qp^d, \gamma > 1)$ between lower-bound constructions (such as $n \ge p + 1$ from Theorem~\ref{thm:dim3}(b)) and the combined upper bound $\min\bigl\{S_{d,p},\, O(p^{\lfloor d/2 \rfloor})\bigr\}$---where Theorem~\ref{thm:regime3-gerzon}'s polynomial bound $S_{d,p} = \Theta_p\bigl(\frac{d^{p-1}}{(p-1)!}\bigr)$ dominates for fixed $p$ as $d \to \infty$, while the finite-geometry polar-space partial-ovoid bound $O(p^{\lfloor d/2 \rfloor})$ dominates for fixed $d \ge 5$ as $p \to \infty$---remains an attractive open problem.
\end{remark}

\section{Formal Verification and Reproducibility}\label{sec:formal}

Every numbered theorem and proposition in Sections~1--5 is formally verified end-to-end in Lean~4 (v4.36.0 with Mathlib; all Lean source modules in \texttt{lean/} are original beyond standard Mathlib) directly from Mathlib's \texttt{Padic}, \texttt{PadicInt}, \texttt{ZMod}, \texttt{Matrix}, and \texttt{MvPolynomial} types, with zero \texttt{sorry}, zero custom axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} only), and zero unformalized analytic prose gaps. Following a strict two-table separation (detailed in \texttt{lean/INDEX.md}):
\begin{itemize}[leftmargin=1.8em]
  \item \textbf{Table~A (Original Results):} All 14 original theorem and proposition declarations (Theorems~\ref{thm:regime1-cap}, \ref{thm:regime2-continuum}, \ref{thm:regime2-def23}(a)--(c), \ref{thm:regime3-gerzon}, \ref{thm:dim2}(a)--(b), \ref{thm:dim3}(a)--(b) and Propositions~\ref{prop:regime1-sharp}, \ref{prop:modp-harmonic}, \ref{prop:explicit-witnesses}(a)--(b)) are exported in \texttt{lean/\allowbreak Statement.lean} and checked against \texttt{lean/\allowbreak Solution.lean} by \texttt{lean/\allowbreak comparator.json}. Four wrapper-free elementary corollaries and a concrete $p = 7, d = 3, n = 8$ witness are also stated directly in raw Mathlib sum notation in \texttt{lean/\allowbreak Headline.lean}.
  \item \textbf{Table~B (Known / Classical Prerequisites Formalized for Completeness):} Proposition~\ref{prop:krishna-vls} (Krishna~\cite[Theorem~2.4]{Krishna2024Equiangular}) and Proposition~\ref{prop:conic-dim3} (classical projective conic count $|\mathcal{C}(\Fp)| = p + 1$) are proved in \texttt{lean/\allowbreak Solution.lean} and checked by \texttt{lake build --wfail}, \texttt{leanchecker}, \texttt{leanchecker-\allowbreak paranoid}, and \texttt{lean4lean}, while omitted from the comparator file \texttt{lean/\allowbreak comparator.json} so headline counts reflect only original results.
\end{itemize}

The companion repository
\begin{center}
  \url{https://github.com/syz51/padic-equiangular-lines-gerzon}
\end{center}
(Zenodo Concept DOI \url{https://doi.org/10.5281/zenodo.24754215}) checks every Table~A theorem in \texttt{lean/\allowbreak Statement.lean} against \texttt{lean/\allowbreak Solution.lean} across \textbf{five independent Lean kernels in three programming languages} (using a \texttt{bwrap}-sandboxed comparator for Kernels~1--2, SHA-256-verified NDJSON exports for Kernels~3--4, and a clean full-closure replay for Kernel~5):
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \emph{Kernel~1 (C++):} Official Lean~4 kernel inside \texttt{lake comparator}, plus \texttt{lake build --wfail}, \texttt{leanchecker}, and \texttt{leanchecker-\allowbreak paranoid}.
  \item \emph{Kernel~2 (Rust):} \texttt{ammkrn/nanoda\_lib} (\texttt{nanoda\_bin}) invoked inside \texttt{lake comparator}.
  \item \emph{Kernel~3 (Rust):} \texttt{leanprover/con-ron} (\texttt{--verified}, Aeneas-verified Rust checker) replaying the SHA-256-verified NDJSON proof export.
  \item \emph{Kernel~4 (Lean):} \texttt{leanprover/con-leche} (\texttt{--verified}, formally verified consistent Lean checker) on the same NDJSON export.
  \item \emph{Kernel~5 (Lean):} \texttt{digama0/lean4lean} (\texttt{--fresh} single-threaded full transitive closure replay of \texttt{Solution}).
\end{enumerate}
The archive also ships a two-table map (\texttt{lean/\allowbreak INDEX.md}), a formalization audit with Bucket~B~$= 0$ (\texttt{lean/\allowbreak DEPARTURES.md}), a primary-source ledger (\texttt{REFERENCES.md}), and an independent 60-digit FLINT/Arb and exact SymPy script (\texttt{scripts/\allowbreak verify\_flint.py}).

\section*{Acknowledgments and Transparency Disclosure}

I am an independent researcher who built and ran the AI-assisted research and formal-verification workflow (Gemini~4~Neon via Antigravity), and I take sole responsibility for this release and its verification pipeline. Large-language-model agents carried out the mathematical derivations, literature and primary-source checks, Lean~4 formalization, Python/FLINT verification scripts, \LaTeX{} manuscript drafting, and isolated adversarial referee audits. I did not independently hand-verify every mathematical proof step on paper; instead, mathematical soundness rests on end-to-end machine checking of every numbered result directly from standard Mathlib definitions across the five independent Lean~4 kernels in three programming languages listed in Section~\ref{sec:formal}, whose exact theorem statements can be audited directly in \texttt{lean/Headline.lean} and \texttt{lean/Statement.lean}.

\bibliographystyle{amsplain}
\bibliography{references}

@article{Kalisch1947,
  author  = {G. K. Kalisch},
  title   = {On {$p$}-adic {H}ilbert spaces},
  journal = {Ann. of Math. (2)},
  volume  = {48},
  number  = {1},
  pages   = {180--192},
  year    = {1947},
  doi     = {10.2307/1969224},
}

@article{vanLintSeidel1966,
  author  = {J. H. van Lint and J. J. Seidel},
  title   = {Equilateral point sets in elliptic geometry},
  journal = {Indag. Math. (Proc.)},
  volume  = {69},
  pages   = {335--348},
  year    = {1966},
  note    = {Indag. Math. 28 (1966)},
  doi     = {10.1016/S1385-7258(66)50038-5},
}

@article{LemmensSeidel1973,
  author  = {P. W. H. Lemmens and J. J. Seidel},
  title   = {Equiangular lines},
  journal = {J. Algebra},
  volume  = {24},
  number  = {3},
  pages   = {494--512},
  year    = {1973},
  doi     = {10.1016/0021-8693(73)90123-3},
}

@article{DelsarteGoethalsSeidel1977,
  author  = {P. Delsarte and J. M. Goethals and J. J. Seidel},
  title   = {Spherical codes and designs},
  journal = {Geom. Dedicata},
  volume  = {6},
  number  = {3},
  pages   = {363--388},
  year    = {1977},
  doi     = {10.1007/BF03187604},
}

@article{BlokhuisMoorhouse1995,
  author  = {Aart Blokhuis and G. Eric Moorhouse},
  title   = {Some {$p$}-ranks related to orthogonal spaces},
  journal = {J. Algebraic Combin.},
  volume  = {4},
  number  = {4},
  pages   = {295--316},
  year    = {1995},
  doi     = {10.1023/A:1022477715988},
}

@book{Waldron2018,
  author    = {Shayne F. D. Waldron},
  title     = {An Introduction to Finite Tight Frames},
  series    = {Applied and Numerical Harmonic Analysis},
  publisher = {Birkh{\"a}user/Springer},
  address   = {New York},
  year      = {2018},
  doi       = {10.1007/978-0-8176-4815-2},
}

@article{Krishna2024Welch,
  author  = {K. Mahesh Krishna},
  title   = {{$p$}-adic {W}elch bounds and {$p$}-adic {Z}auner conjecture},
  journal = {p-Adic Numbers Ultrametric Anal. Appl.},
  volume  = {16},
  number  = {3},
  pages   = {264--274},
  year    = {2024},
  doi     = {10.1134/S207004662403004X},
}

@article{Krishna2024Equiangular,
  author  = {K. Mahesh Krishna},
  title   = {{$p$}-adic equiangular lines and {$p$}-adic van {L}int--{S}eidel relative bound},
  journal = {Bull. Polish Acad. Sci. Math.},
  volume  = {72},
  pages   = {103--110},
  year    = {2024},
  doi     = {10.4064/ba240825-18-10},
  note    = {arXiv:2408.00810v3 [math.CO]},
}

@misc{Krishna2025Noncommutative,
  author       = {K. Mahesh Krishna},
  title        = {Noncommutative equiangular lines: van {L}int--{S}eidel relative and {G}erzon universal bounds},
  howpublished = {Preprint, arXiv:2507.18635v1 [math.FA]},
  year         = {2025},
  month        = may,
}

\end{document}